\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\usepackage{graphicx}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}

\title{Optimal gambling to reach a target in minimum expected time}
\author{Christopher D. Long}
\date{15 December 2026}
\hypersetup{pdftitle={Optimal gambling to reach a target in minimum expected time},
 pdfauthor={Christopher D. Long},
 pdfkeywords={optimal gambling, Kelly criterion, hitting time, sequential testing, stochastic control}}
\begin{document}
\maketitle
\begin{abstract}
A gambler bets on independent trials of a favorable binary game to minimize the expected time to reach a fixed target. We construct an optimal stationary policy from finite tables and bound the error in expected time at each stage. Kelly betting is an optimal first action at every sufficiently small fortune exactly when the logarithmic loss is an integer multiple of the logarithmic gain. Yet for every favorable game, even switching freely between Kelly and a bet to reach the target in one win can be strictly suboptimal at arbitrarily small fortunes. This settles Runyan's conjecture about Breiman's threshold strategy. In Hayes's game we obtain the value and a policy at every fortune, with a change of strategy at $11/27$.

We prove local Lipschitz continuity in the win probability. As the initial fortune tends to zero, the excess expected time under pure Kelly has positive lower limit exactly in the noninteger case. At even money, adaptive choice among the wagers in Runyan's maximin-drift proposal can be strictly suboptimal. For equal logarithmic gains and losses they suffice near zero exactly up to win probability $a/(1+a)$, where $a>1$ solves $a^4-a^3-1=0$.
\end{abstract}

\section{The problem and the results}

In the last question of his 1961 paper, Breiman \cite[p.~78, (5.18)]{breiman} asks how to minimize the expected number of bets needed to reach a target in a favorable even-money game. He proposes playing Kelly below a threshold and staking just enough to reach the target above it. Runyan \cite[Ch.~4, Theorem~1 and \S4.9]{runyan} disproved the threshold conjecture for every win probability at least $0.99$ and strictly less than one. His proof compares two initial rounds from fortune $1/2$ after restricting the possible thresholds. He also reports failure at $0.94$ without proof \cite[pp.~101--102]{runyan}. He conjectured that no favorable even-money bias admits a threshold optimal from every start \cite[pp.~65--66]{runyan}. See also Sudderth \cite[slides 19 and 36]{sudderth}. Hayes \cite{hayes} gives a counterexample at odds of two to one and observes a feature near $0.41$ in his numerical bounds. We settle Runyan's conjecture, characterize when Kelly is an optimal first action throughout an interval next to zero, and construct an optimal policy for every starting fortune.

Normalize the target to one. Write $p$ for the probability of heads and $q=1-p$. We allow fixed net odds $(1-r)/r$ to one, where $0<r<p<1$. Breiman's case is $r=1/2$. A stake $b\in[0,x]$ produces fortunes
\[
 y=x+(1-r)b/r,\qquad z=x-b,\qquad ry+(1-r)z=x .
\]
The tosses are independent. Play stops at the first fortune at least one, at time $\tau$, with infinite time charged on failure. Write $V(x)=\inf\E\tau$ and set $V(0)=\infty$, $V(x)=0$ for $x\ge1$. Extra capital can be kept in reserve. Thus $V$ is nonincreasing and we can cap the winning fortune at one by reducing the stake.

Let $\PP$ denote the true law and $\Q$ the coin law with heads probability $r$. Put
\[
 A=p/r,\quad B=q/(1-r),\quad h=\log A,\quad d=-\log B,\qquad
 D=ph-qd>0 .
\]
Here $D$ is relative entropy. The Kelly wager \cite{kelly} produces $(Ax,Bx)$. The target wager produces $(1,(x-r)/(1-r))$ when $x\ge r$.

\begin{theorem}[Kelly near zero]\label{classification}
There is an $\eta>0$ such that Kelly is an optimal first wager for every $x\in(0,\eta]$ if and only if
\begin{equation}\label{criterion}
 \frac d h=\frac{\log((1-r)/q)}{\log(p/r)}\in\{1,2,\ldots\}.
\end{equation}
At even money no rational $p\in(1/2,1)$ has this property.
\end{theorem}

\begin{theorem}[Two wagers do not suffice]\label{two}
For every $0<r<p<1$, at arbitrarily small $x>0$ the infimum of $\E\tau$ over policies using only Kelly and target wagers is strictly larger than $V(x)$. This includes randomized, history-dependent choices between the wagers.
\end{theorem}

Runyan \cite[pp.~93--94, 102--103]{runyan} identified the integer case at even money and proved that playing Kelly all the way is optimal on the geometric grid $x=A^{-k}$. Theorem~\ref{classification} asks about every fortune in an interval, including those between grid points.

The first theorem allows an unrestricted continuation. The second restricts the player at every turn, including after a string of wins. Thus even a threshold chosen separately for each starting fortune cannot always achieve the optimum.

\begin{theorem}[Strategy for every fortune]\label{main}
For $0<x<1$ use the integer-indexed tables in Section~\ref{tables} with terminal prices \eqref{terminal}, $n$ stages and $s=(n+2)^2$. At each current fortune $x$ bet the upper limit, as $n\to\infty$, of the first stakes returned by these tables at $x$. This single stationary rule minimizes $\E\tau$ simultaneously for all $x$. The time budgets $W_n(x)$ converge to $V(x)$ with the explicit two-sided bounds in Theorem~\ref{rate}.
\end{theorem}

Runyan proved continuity and strict decrease of the value on $(0,1)$ at even money \cite[Ch.~4, Theorems~2 and~4]{runyan}. He proved existence of a stationary optimum there and stated the extension to favorable fixed odds \cite[Ch.~4, Lemma~10 and Remark~8]{runyan}. The contribution of Theorem~\ref{main} is the selection of the stakes from finite tables. We prove the first two results using the probability of a hit under the law that makes the wager fair. Section~\ref{hayes} gives a piecewise affine solution for Hayes's game. Section~\ref{tables} constructs the general policy. The finite error bounds apply to time, and do not require uniqueness of the optimal wager. Section~\ref{runyansec} returns to three questions from Runyan's dissertation.

\section{The price of reaching the target}\label{price}
Write $L(x)=D^{-1}\log(1/x)$ for $0<x\le1$ and $C=h/D$. Then
\begin{equation}\label{sand}
 L(x)\le V(x)\le L(x)+C .
\end{equation}
For even money these bounds are Runyan's inequality~(2) and Lemma~4 \cite[pp.~69--74]{runyan}. We give a direct argument for general odds. The bankroll is a nonnegative $\Q$-martingale, so $\Q(\tau<\infty)\le x$ by bounded stopping. Let $S_t$ be the log likelihood ratio of the first $t$ tosses under $\PP$ relative to $\Q$. It starts at zero and has steps $h,-d$ with $\PP$-mean $D$. Summation over stopping prefixes gives $\E_{\PP} e^{-S_\tau}=\Q(\tau<\infty)$ when $\E_{\PP}\tau<\infty$. Wald's identity for bounded increments and Jensen give the lower bound. For Kelly the log fortune increases by $S_t$, and $S_{\tau\wedge n}\le\log(1/x)+h$. Taking expectations and then limits gives the upper bound. Here Wald's identity follows by summing the expectations of the increments multiplied by $\mathbf1_{\{\tau\ge j\}}$ at step $j$, using independence from the past and absolute summability for finite mean. We can condition on any independent random seed throughout.

\paragraph{Existence.} Label every finite binary word by a fraction in $[0,1]$ of the bankroll and allow fictitious play after a hit. These labels form a compact metrizable product. For each fixed word the event of no hit through its length is open in the initial fortune and the labels. The sum of survival probabilities is therefore lower semicontinuous. Compactness gives attainment and lower semicontinuity of $V$. In particular
\begin{equation}\label{bell}
 V(x)=1+\min_{0\le b\le\min(x,r(1-x)/(1-r))}
        \{pV(y)+qV(z)\},\qquad 0<x<1 .
\end{equation}
In Section~\ref{tables} we eliminate the continuous minimization from the prescription.

\paragraph{Replication.}
A stopping rule on the coin tree has a price $\Q(\tau<\infty)$. Any strategy reaching the target pays at least this much initially. Conversely, at a live prefix $e$ assign the conditional price $\Q(\tau<\infty\mid e)$. The parent price is the $r,1-r$ average of its children. When the heads price is at least the tails price, the stake $r$ times their difference replicates these prices, reaching one by $\tau$. In our constructions all prices before stopping are strictly below one.

If a strategy exhausts its price bound, meaning $\Q(\tau<\infty)=x$, the actual wealth at \emph{every} live prefix equals that conditional price. Indeed the conditional bound holds at each prefix, and partitioning at any finite depth and using the stopped $\Q$-martingale leaves zero total slack. In particular every hit is exact.

\paragraph{Restricting the actions.}
To show a strict gap it suffices to exclude attainment by a two-wager policy. At a fixed start the binary choices at finite words form a compact product. A target choice at $w<r$ is forbidden on live histories, an open violation, so admissibility is closed. More explicitly one can extend the target stake continuously by clipping it to the available fortune before testing admissibility. Lower semicontinuity gives a minimum, and mixing cannot improve it.

\section{When the log loss is not an integer multiple of the gain}

The argument starts with a one-sided sequential likelihood ratio test. For the classical two-decision optimality theorem see Wald and Wolfowitz \cite{ww}, and for tests of power one see Robbins \cite{robbins}. Here the test can run forever under $\Q$. We give the argument for this setting, since we need the exact wealth on the winning branch even when the boundary can be hit with equality.

For $t>0$ write $\sigma_t=\inf\{j:S_j\ge t\}$ and $F(t)=\Q(\sigma_t<\infty)$, taking $F(t)=1$ for $t\le0$. The overshoot is at most $h$, so bounded stopping gives $\E_{\PP}\sigma_t\le(t+h)/D$ and $0<F(t)\le e^{-t}$. The children of the price $F(t)$ are $F(t-h)$ and $F(t+d)$, in decreasing order. Thus this rule is replicable.

\begin{lemma}\label{barrier}
For $t>0$, at $x=F(t)$ the replicated rule is the unique optimal policy up to the hit. Its first winning fortune is $F(t-h)$.
\end{lemma}
\begin{proof}
Over deterministic stopping times of finite $\PP$-mean (including time zero) put
\[
 v(\lambda)=\inf_\tau\{\E_{\PP}\tau+\lambda\Q(\tau<\infty)\},\qquad
 c=\inf_{\Q(\tau<\infty)<1}\frac{\E_{\PP}\tau}{1-\Q(\tau<\infty)} .
\]
Here $1\le c<\infty$ by the first-passage examples. The function $v$ is Lipschitz with constant one. Stopping immediately is uniquely optimal for $\lambda<c$, is optimal at $c$, and is strictly suboptimal for $\lambda>c$. Splitting at the first toss gives
\[
 v(\lambda)=\min\{\lambda,\ 1+p v(\lambda/A)+qv(\lambda/B)\}.
\]
At $c$ the two entries agree by continuity from above. Start at $\lambda=c e^t$. Continuing until the parameter $\lambda e^{-S_j}$ first falls to $c$ or below always uses a minimizing action. Iteration to $\sigma_t\wedge n$ and discarding the nonnegative continuation term gives
\[
 v(\lambda)\ge \E_{\PP}(\sigma_t\wedge n)+\lambda\Q(\sigma_t\le n).
\]
Pass to the limit to obtain equality with the cost of $\sigma_t$. The price bound now shows $V(F(t))=\E_{\PP}\sigma_t$, and every optimum must have price $F(t)$ and minimize the penalized objective.

Before the first crossing, stopping incurs strictly more than the optimal penalized cost. Each finite prefix has positive probability, so replacing such a decision would strictly improve the objective. Thus the hit time $\tau$ of any optimizer at capital $F(t)$ satisfies $\tau\ge\sigma_t$. Since $\E_{\PP}\tau=V(F(t))=\E_{\PP}\sigma_t$, these times coincide almost surely. Conditional price equality now fixes the wealth at every live prefix and therefore fixes every stake. The same conclusion holds for almost every seed of a randomized optimum.
\end{proof}

\paragraph{A forced period.} Suppose Kelly were optimal as the first action at every $F(t)$ for all sufficiently large $t$. Then $G(t)=e^tF(t)$ would satisfy $G(t-h)=G(t)$ there. But
\begin{equation}\label{harmonic}
 G(t)=pG(t-h)+qG(t+d)\quad(t>0),\qquad G(t)=e^t\quad(t\le0).
\end{equation}
The eventual period $h$ propagates to $G(s+h)=G(s)$ for \emph{all} $s>-h$. Indeed, subtract \eqref{harmonic} at $s+h$ from the equation at $s+2h$. If the period holds at $s+h$ and $s+h+d$, it follows at $s$. Repeat in strips of width $h$. Then \eqref{harmonic} forces $G(t+d)=G(t)$ for $t>0$. Reducing $t$ and $t+d$ modulo $h$ into $(-h,0]$ gives identical exponentials, hence identical representatives. This requires $d/h$ to be integral. Otherwise arbitrarily large $t$ violate Kelly optimality, and at $F(t)<r$ a target stake is impossible. This proves necessity in Theorem~\ref{classification} and proves Theorem~\ref{two} in this case.

\section{Integer multiples and the exact linear intervals}
Now suppose $d=mh$ for an integer $m\ge1$.

Let $Z_j=S_j/h$. Its steps are $+1,-m$ and its drift is $\mu=p-mq>0$. For $k\ge0$ an integer and $x\in[A^{-k-1},A^{-k}]$ put
\[
 \theta=\frac{x-A^{-k-1}}{A^{-k}-A^{-k-1}} .
\]
The secant of $-\log_A u$ between these two nodes lies below the function on the entire lattice $u=A^{-\ell}$, $\ell\in\mathbb Z$. The price bound and Wald's identity imply
\begin{equation}\label{chord}
 V(x)\ge (k+1-\theta)/\mu .
\end{equation}
Equality for a finite-mean policy is equivalent to exhausting the price and stopping with $Z_\tau\in\{k,k+1\}$ almost surely. At a live prefix with $Z_j=l$ this forces the wealth into
\begin{equation}\label{band}
 [A^{l-k-1},A^{l-k}],
\end{equation}
by conditional price equality and change of measure. Indeed, the conditional price is $\E_{\PP}[A^{l-Z_\tau}\mid\text{prefix}]$. The interval also holds at the hit. In particular the first visit to $k+1$ cannot occur strictly before the hit, since its lower endpoint is one. Under equality $\theta=\PP(Z_\tau=k)$.

\begin{theorem}[Sharp interval criterion]\label{fill}
For an integer $k\ge1$ the lower bound \eqref{chord} is attained throughout $[A^{-k-1},A^{-k}]$ if and only if
\begin{equation}\label{fillcond}
                      p^k(1+p)\le1.
\end{equation}
Otherwise the bound is strict whenever $1-p^{k+1}<\theta<p^k$.
\end{theorem}
\begin{proof}
On the prefix of $k$ consecutive heads a deterministic policy attaining equality must either stop, giving $\theta\ge p^k$, or continue, in which case another head forces a hit at $k+1$, giving $\theta\le1-p^{k+1}$. Existence of an optimal deterministic policy proves the strict assertion.

For sufficiency, consider the words that first reach $k$. A word with $j$ tails has mass $a=p^k(p^m q)^j$ under $\PP$. The masses sum to one because passage is almost sure with finite mean, by the estimate for $\sigma_{kh}$. List them in decreasing order, with arbitrary order among ties. The sum $R$ of the masses after this word satisfies
\[
 R\ge(p^m q)^j(1-p^k).
\]
Indeed, start with $j$ blocks each consisting of one tail followed by $m$ heads. Each block returns to zero without going above it. Then require at least one tail before first reaching $k$. Every resulting word has more than $j$ tails.

At each word one can assign conditional probability $0$, $q$ or $1$ to finishing at $k$. For zero, continue to $k+1$. For one, stop immediately. For $q$, take one more step, stopping at $k+1$ on heads and waiting for the first return to $k$ on tails. The three choices suffice because
\[
 R/a\ge p^{-k}-1\ge\max(p,q).
\]
The bound by $p$ is \eqref{fillcond}, and $p^{-k}-1\ge q/p\ge q$. Thus the intervals $[0,R]$, $[qa,qa+R]$, $[a,a+R]$ cover $[0,a+R]$. Choose a digit that leaves the required remainder between zero and $R$ and repeat. The tails tend to zero. This is the interval argument for subsums of a series, here with three choices at each word (compare Kakeya's criterion in \cite[Theorem~1.1]{kakeya}).

The resulting stopping time has mean bounded by that of first passage to $k+1$. Change of measure gives price $\theta A^{-k}+(1-\theta)A^{-k-1}=x$. At level $l$ its conditional price is $\E_{\PP}[A^{l-Z_\tau}\mid\text{prefix}]$, so the two child prices lie in the ordered intervals \eqref{band} for $l+1$ and $l-m$. Live prices are strictly below one for $l<k$. At a live visit to $k$ there is a positive chance of stopping at $k+1$. Thus the rule is replicable and achieves equality.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{classification}]
Let $k_0$ be the least positive integer satisfying \eqref{fillcond}. Take $\eta=A^{-k_0-1}$. Write $x\in[A^{-k-1},A^{-k}]$ with $k\ge k_0+1$. The Kelly children $Ax,Bx$ are in the cells indexed by $k-1,k+m$ with the same interpolation parameter $\theta$. Theorem~\ref{fill} gives
\[
 1+pV(Ax)+qV(Bx)=
 1+\frac{p(k-\theta)+q(k+m+1-\theta)}{\mu}
 =\frac{k+1-\theta}{\mu}=V(x).
\]
At even money $A+B=2$, so $A+A^{-m}=2$. For $m=1$ it forces $A=1$. For each $m\ge2$ strict convexity, negative derivative at one and a value above two at $A=2$ give exactly one root in $(1,2)$. A rational $p$ would give a rational root $A=2p$ of the monic integer polynomial $X^{m+1}-2X^m+1$. Such a root is integral, which is impossible in $(1,2)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{two}]
Choose a real $w$ in the interval
\begin{equation}\label{window}
 \frac{r+(1-r)B}{A}< w < r+(1-r)B/A^2 .
\end{equation}
It lies inside $(A^{-2},A^{-1})$ by $rA+(1-r)B=1$. Its length is $(1-1/A)(r-(1-r)B/A)>0$, since $r/(1-r)=\sum_{i=1}^m A^{-i}$. Start at $x=A^{-N}w$ with $k=N+1$ large enough for Theorem~\ref{fill}. Under an optimal two-wager rule, the first $N$ consecutive wins must be Kelly wins, since a target win would stop too early. At the resulting fortune $w$ a target wager leaves $(w-r)/(1-r)<B/A^2$ on a loss, violating \eqref{band} or feasibility. A Kelly win instead brings the fortune to $Aw$. A further Kelly win overshoots one. A target wager there leaves $(Aw-r)/(1-r)>B$ on a loss, again violating \eqref{band}. These finite positive-probability branches exclude optimality and give a strict gap by compactness.

\end{proof}

\paragraph{An even-money example.}
Runyan's example \cite[p.~103]{runyan} has $p=\varphi/2$ and $r=1/2$, where $\varphi=(1+\sqrt5)/2$. Then $A=\varphi$, $B=\varphi^{-2}$, $m=2$, and $w=1/2$ satisfies \eqref{window}. Runyan obtains optimality of Kelly at $\varphi^{-j}$, $j\ge1$. Between these grid points the conclusion can change. Every $x=\varphi^{-N}/2$ with $N\ge2$ witnesses Theorem~\ref{two}, since $p^3(1+p)<1$. Its exact value is given by \eqref{chord}.

\section{An elementary solution of the game of Hayes}\label{hayes}

Let $p=2/3$ and $r=1/3$. Here $A=2$, $B=1/2$, $\mu=1/3$. Write
\[
 P_k(x)=3(k+2-2^{k+1}x),\quad I_k=[2^{-k-1},2^{-k}],
 \qquad f(x)=(3x-1)/2.
\]
For $k=1$ the open interval $1-p^2<\theta<p$ in Theorem~\ref{fill} becomes $7/18<x<5/12$. All intervals with $k\ge2$ satisfy \eqref{fillcond}. The affine lower bound $V\ge P_k$ from \eqref{chord} holds globally on $(0,1]$ for every $k$, by the same secant argument.

\begin{theorem}\label{formula}
For $x\in I_k$, $k\ge1$, the value is $P_k(x)$ except on $7/18<x<5/12$, where
\begin{equation}\label{bump}
 V(x)=\min\{20/3-6x,\ 14-24x\}.
\end{equation}
For $1/2\le x<1$ use $V(x)=1+V(f(x))/3$ until the argument is below $1/2$. On $I_1$ the excess above $P_1$ peaks at $11/27$, with height $1/9$.
\end{theorem}

\begin{figure}[ht]
\centering\includegraphics[width=.95\linewidth]{hayes.pdf}
\caption{The two linear costs cross at $11/27$. The right panel shows exactly the discrepancy from the lattice lower bound in the interval studied by Hayes \cite[Fig.~1]{hayes}.}
\end{figure}

\paragraph{Lower bounds.}
At a dyadic start $2^{-k}$, Kelly reaches one without overshoot, giving $3k$ by bounded stopping and Wald's identity. For $1/2\le x<1$, monotonicity gives $V(x)\le3$. Any optimal action with winning fortune $y<1$ would give
\[
 V(x)=1+\tfrac23 V(y)+\tfrac13 V(z)>2+\tfrac13V(x).
\]
Indeed reaching one needs at least the first head, and its mean waiting time $3/2$ is a strict lower bound from any fortune below one. Equality would require a hit on the first head almost surely, an event of $\Q$-probability one, contrary to the price bound. Thus the capped target action is optimal, as in \cite[Lemma 3.3]{hayes}. The recursion terminates since the deficit multiplies by $3/2$ after a loss.

For every $y<1$, $V(y)\ge4-3y$. Below $1/2$ use $P_1$ and above it use $1+P_0(f(y))/3$. Hence if the first win misses, $y+2z=3x$ gives
\[
 1+\tfrac23 V(y)+\tfrac13 V(z)
 \ge 1+\tfrac23(4-3y)+\tfrac13 P_1(z)=20/3-6x .
\]
If the win hits, the cost is at least $1+P_3(f(x))/3=14-24x$. This proves the requisite lower bound in the gap.

\paragraph{A policy attaining all the bounds.}
Use the following winning fortunes $y$. The losing fortune is $z=(3x-y)/2$ and the stake is $(y-x)/2$. When given a choice, take the first listed $y$ for which $z$ lies in the indicated interval.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Starting fortune & Winning fortune $y$ & Losing fortune $z$\\
\midrule
$I_k$, $k\ge2$, $u=2^{-k}$ & $u,\ 3u/2,\ 2u$ & $[u/4,u/2]$\\
$[1/4,7/18]$ & $1/2,\ 2/3$ & $[1/8,1/4]$\\
$[7/18,11/27]$ & $2/3$ & $[1/4,5/18]$\\
$[11/27,5/12]$ & $1$ & $[1/9,1/8]$\\
$[5/12,1/2]$ & $1$ & $[1/8,1/4]$\\
$[1/2,1)$ & $1$ & $f(x)$\\
\bottomrule
\end{tabular}
\end{center}
The intervals for $y+2z$ cover the stated ranges. Both adjacent rules work at shared endpoints. To avoid circular induction, call the proposed function $U$. It satisfies $U(1/2)=3$, $U(2/3)=2$, $U(1)=0$. In the first row $U(y)=P_{k-1}(y)$ even for $k=2$, since $3/8<7/18$. In the second and fifth rows $U(y)=P_0(y)$. These three rows use
\[
 1+\tfrac23 P_{k-1}(y)+\tfrac13 P_{k+1}(z)=P_k(x).
\]
The middle two rows attain the respective lines in \eqref{bump} by substitution. Thus $U(x)=1+\tfrac23U(y)+\tfrac13U(z)$ along this rule. Nonnegativity gives $\E(\tau\wedge n)\le U(x)$ for every $n$. This proves attainment throughout, using the already established target recursion for the lower bound above one half.

At $7/18$ the winning and losing fortunes are $2/3$ and $1/4$, giving Hayes's stake $5/36$ and proving his upper bound $13/3$ sharp \cite[Lemma~3.6]{hayes}. At $11/27$ the stakes $7/54$ and $8/27$ both give $38/9$. Below this switch inside the gap a target bet is strictly inferior. Above it inside the gap a win that misses is strictly inferior.

\section{A finite construction with an error bound}\label{tables}
\subsection{The table}
Choose integers $n\ge1$ and $s\ge n+2$. A budget index $j$ represents $j/s$ rounds. The entry $a_i(j)$ is the least capital for that budget in a rounded problem with $i$ stages left and terminal cost based on $L$. Use the terminal prices and recursion below.
\begin{align}
 a_0(j)&=\exp(-Dj/s), \qquad j\ge0,\label{terminal}\\
 a_i(j)&=\min\left(\{1\}\cup
 \left\{r a_{i-1}(u)+(1-r)a_{i-1}(v):
 0\le u\le v,\ s+pu+qv\le j\right\}\right).\label{rec}
\end{align}
The indices are integers. For each $u\le j-s$ one need only try $v=\lfloor(j-s-pu)/q\rfloor$ since the entries are nonincreasing. Define
\[
 J_i(w)=\min\{j:a_i(j)\le w\},\qquad W_i(w)=J_i(w)/s .
\]
The terminal budget covers the logarithmic lower bound. A separate tail allowance below covers actual Kelly play. At $0<w<1$ and $i>0$, take a minimizing pair for $a_i(J_i(w))$, breaking ties by the least $u$ among the pairs tested with maximal $v$ for that $u$. Stake
\begin{equation}\label{action}
 b_i(w)=\min\left\{r\big(a_{i-1}(u)-a_{i-1}(v)\big),\
                  r(1-w)/(1-r)\right\}.
\end{equation}
This carries any surplus as cash and caps a win at the target. Each child has at least the prescribed capital. Recompute the index at the new fortune with one fewer stage. At stage zero use Kelly until success.

\subsection{Why this works}
For the finite bounds one can use rational terminal prices instead, with $a_0(0)=1$ and a nonincreasing sequence satisfying
\begin{equation}\label{round}
 e^{-Dj/s}\le a_0(j)\le e^{-D(j-1)/s}\qquad(j\ge1).
\end{equation}
All the bounds below include this choice. For $0<w\le1$,
\begin{equation}\label{close}
 L(w)\le W_i(w)\le V(w)+(i+2)/s .
\end{equation}
At $i=0$ this follows by rounding up. For the lower bound at a parent, $1+pL(y)+qL(z)\ge L(w)$ by log optimality of Kelly (differentiate in the stake). Apply induction to the children of \eqref{action}. For the upper bound, take optimal children in \eqref{bell}. Their required indices are ordered since $y\ge z$. They give a feasible parent index $\lceil s+pJ_{i-1}(y)+qJ_{i-1}(z)\rceil$. This proves finiteness and the induction. Also $W_i(1)=0$.

\begin{theorem}[Certified approximation]\label{rate}
For $0<x<1$ let $K=C+1+D^{-1}\log(1/r)$, $\alpha=4q^2/K^2$ and $\rho=e^{-\alpha/2}$. If $T_{n,s}$ is the expected time of the finite prescription followed by Kelly, then
\begin{equation}\label{cert}
 W_n(x)-(n+2)/s\ \le\ V(x)\ \le\ T_{n,s}(x)\
 \le\ W_n(x)+C\min\{1,e^{\alpha W_n(x)}\rho^n\}.
\end{equation}
One may replace the minimum in the last term by the actual probability of surviving the first $n$ stages.
\end{theorem}
\begin{proof}
At a live node let $\Delta$ be the child's recomputed budget in rounds minus the parent's. Then $\E(\Delta\mid w)\le-1$. At stage $i$ both children have wealth at most $w/r$. Since $(i+2)/s\le1$, \eqref{sand} and \eqref{close} give $\Delta\ge-K$. The winning child has the smaller or equal budget, hence the loss increment is at most $(pK-1)/q$. Thus the conditional range has length at most $K/q$. Hoeffding's exponential estimate \cite{hoeffding} gives
\[
 \E(e^{\alpha\Delta}\mid w)\le
 \exp(-\alpha+\alpha^2 K^2/(8q^2))=\rho .
\]
Indeed the second derivative of the log moment generating function is a tilted variance, bounded by one quarter the squared range. Integrate twice. Discarding hit branches only decreases the exponential moment. On each surviving branch the final exponential is at least one, giving $\PP(\tau>n)\le e^{\alpha W_n(x)}\rho^n$ for the finite prescription.

Summing the budget decreases up to the hit or stage zero bounds the mean elapsed time plus the mean residual budget by $W_n(x)$. Kelly costs at most that residual budget plus $C$ on survivors by \eqref{sand}. This proves the right side of \eqref{cert}. The left side is \eqref{close}.
\end{proof}

\paragraph{Finite size.}
At the root it suffices to tabulate through $\lceil s(L(x)+C+1)\rceil$. Increase this cap by $\lceil spK/q\rceil$ at each successive depth. To verify truncation, at any queried least index $j=J_i(w)$, both prescribed indices divided by $s$ are at least $L(w)-D^{-1}\log(1/r)$, since their required fortunes are at most $w/r$. Hence $u,v\ge j-sK$ and $v\le j+spK/q$. The same argument applies at $w=a_i(j)<1$ whenever $j$ is the least index for that price. Any entry on a plateau may use its first index. In particular every entry below a cap retains its exact minimum by backward induction. For the stake at a queried least index even the largest feasible $v$ for a minimizing $u$ is within the next cap. With largest cap $M$, the tables need $O(nM^2)$ arithmetic operations and $O(nM)$ stored entries.

For rational $p,r$ one may round the terminal prices up on a common dyadic mesh finer than $e^{-DM/s}(e^{D/s}-1)$. Indeed a common integer power of the prices is rational, so comparisons to mesh points can be made by integer powers. Successive rows then need only rational arithmetic. For fixed odds and bias, \eqref{cert} permits $n=O(1+L(x)+\log(1/\varepsilon))$ and $s=O((n+2)/\varepsilon)$ for additive error $\varepsilon\in(0,1)$. The bound concerns arithmetic operations. The constants deteriorate as the edge vanishes.

\begin{proof}[Proof of Theorem~\ref{main}]
With the indicated $s$, \eqref{cert} gives $T_{n,s}(x)\to V(x)$. Let $b_{n,s}(x)$ be the stake from \eqref{action} with $n$ stages left. Its cost with optimal continuations lies between $V(x)$ and $T_{n,s}(x)$. The stakes lie in the compact interval in \eqref{bell}. Lower semicontinuity in \eqref{bell} makes every cluster point of first stakes optimal, in particular their upper limit. The selection $b^*(x)=\limsup_n b_{n,(n+2)^2}(x)$ is Borel since each finite rule is piecewise Borel. Iterating the equality in \eqref{bell} for this rule gives $\E(\tau\wedge m)\le V(x)$ for each $m$, and monotone convergence finishes the proof. No convergence rate for the stakes themselves is asserted.
\end{proof}

\paragraph{A shorter convergence argument.}
The accumulated budget bound gives $n\PP(\tau>n)\le\E(\tau\wedge n)\le W_n(x)$, so one can replace the exponential estimate in the proof of Theorem~\ref{rate} by $\PP(\tau>n)\le W_n(x)/n$. This weaker estimate alone suffices for convergence at each fixed $x$.

\section{Three questions from Runyan's dissertation}\label{runyansec}

\subsection{Dependence on the win probability}

Runyan \cite[Ch.~4, Lemma~3 and Remark~1, pp.~70, 74]{runyan} proved monotonicity in the win probability at even money and conjectured continuity. We give relative bounds uniform in the starting fortune.

\begin{theorem}\label{bias}
Fix $r$ and write $V_p$ for the value at bias $p$. Set
\[
 H_p=\frac{h+\log(1/r)}{D},\qquad M_p=\frac{H_p-1}{1-p},
\]
where $h,D$ are evaluated at $p$. For $r<p<p'<1$ and $0<x<1$,
\[
 \frac{p'-p}{p'} V_p(x)\ \le\ V_p(x)-V_{p'}(x)\
 \le (p'-p)M_{p'}V_p(x).
\]
In particular $p\mapsto V_p(x)$ is strictly decreasing and locally Lipschitz.
\end{theorem}
\begin{proof}
At a $p$-optimal capped action with children $y,z$ set $g=V_p(z)-V_p(y)$. Since $V_p(z)\ge V_p(x)$, the Bellman equality gives $pg\ge1$. Also $y\le x/r$, so \eqref{sand} gives $1+qg=V_p(x)-V_p(y)\le H_p$. Thus $1/p\le g\le M_p$ at every live state.

Use the $p$-optimal rule under bias $p'$. The mean decrease of $V_p$ per live step is $1+(p'-p)g\ge 1+(p'-p)/p$. Summing to the hit or a bounded horizon and using nonnegativity gives $V_{p'}(x)\le (p/p') V_p(x)$. In the reverse direction the mean decrease of $V_{p'}$ under bias $p$ using the $p'$-optimal rule is at least $1-(p'-p)M_{p'}$. When positive this gives the upper bound on the difference by the same argument. Otherwise that bound is immediate. On compact bias intervals the constants and $V_p(x)$ are bounded by their formulas and \eqref{sand}.
\end{proof}

\subsection{The additive cost of playing Kelly throughout}

Write $K_p(x)$ for the expected time under pure Kelly. By \eqref{sand} and its proof, $K_p(x)/V(x)\to1$ as $x\downarrow0$. Runyan \cite[pp.~63, 72--74, 93--94]{runyan} also considers the additive difference. Breiman's asymptotic comparison \cite[Theorem~1, (3.2), p.~68]{breiman} fixes a competing strategy as the target increases. The inference on p.~73 of \cite{runyan} would require convergence against the optimum chosen separately for each target. The distinction matters even for nonlattice log fortunes. The logarithmic lower bound used there remains valid by \eqref{sand}.

\begin{theorem}\label{additive}
If $d/h=m$ is an integer, then
\[
 \liminf_{x\downarrow0}(K_p(x)-V(x))=0,\qquad
 \limsup_{x\downarrow0}(K_p(x)-V(x))=h/D .
\]
Otherwise $\liminf_{x\downarrow0}(K_p(x)-V(x))>0$.
\end{theorem}
\begin{proof}
For integer $m$ and sufficiently large $k$, on $[A^{-k-1},A^{-k})$ Kelly takes $(k+1)/\mu$ rounds in expectation, since it first crosses at level $k+1$. Theorem~\ref{fill} gives an excess of $\theta/\mu$. This proves both limits and sharpens the even-money bound of Runyan \cite[Ch.~4, Theorem~3]{runyan}.

For the other case we adapt Runyan's coupling \cite[Ch.~4, Theorem~4]{runyan}. For $0<u<v<1$ with $v-u\ge a>0$, choose $N$ such that $\max(r,1-r)^N<a$. Then
\[
 V(u)-V(v)\ge\min(p,q)^N.
\]
Indeed, follow a capped optimal tree from $u$. With the extra capital at $v$, increase the winning child up to one while keeping the losing child unchanged, then allocate any remainder to the losing child. These are feasible ordered children by the pricing identity. To exhibit a path with a time saving, select heads if the original win misses the goal and tails if it hits the goal. Along this selected path the original player stays live and the wealth gap grows by $1/r$ or $1/(1-r)$ until the richer player hits first. This must occur within $N$ steps, since otherwise the gap would exceed one. On every other path the richer player stays at least as rich until a hit, so the stated saving follows.

Suppose now $d/h$ is nonintegral. For $x=e^{-t}$ with $h\le t\le2h$, consider two prefixes ending at first passage of $t$. Take all heads, or one tail followed by heads. The overshoots on them are
\[
 h\lceil t/h\rceil-t,\qquad h\lceil(t+d)/h\rceil-t-d .
\]
They differ by at least $\delta=\operatorname{dist}(d,h\mathbb Z)>0$. Each prefix has probability at least $\beta=q p^{\lceil 2+d/h\rceil}$. Hence
\[
 x-F(t)=x\E_{\PP}(1-e^{-(S_{\sigma_t}-t)})
 \ge A^{-2}\beta(1-e^{-\delta}).
\]
By Lemma~\ref{barrier}, $K_p(x)=V(F(t))$. The coupling gives a uniform positive gap throughout $[A^{-2},A^{-1}]$. From any smaller start Kelly enters this interval almost surely before hitting one, since an up-step multiplies wealth by $A$. Switching to the optimal policy there saves at least the same constant in expectation.
\end{proof}

\subsection{Wagers that reach the goal after a prescribed number of wins}

Runyan \cite[\S4.11, pp.~103--107]{runyan} proposes maximizing log drift among fractions that would reach one exactly after some number $j$ of consecutive wins if held fixed. His simulations led him to doubt global optimality. At general odds the corresponding winning fortunes from $x$ are
\[
 y_j(x)=x^{1-1/j},\qquad j=1,2,\ldots,\qquad r y_j(x)\le x .
\]
At each play we allow every feasible index, regardless of drift, including $j=\infty$ for a zero stake.

For a strict gap it suffices to exclude a deterministic optimum in this class. Indeed the indices form a compact set under $j\mapsto1/j$. Replace $y_j(x)$ by $\min(y_j(x),x/r)$, extended by zero at zero. This is jointly continuous, and clipping at a live node risks ruin on tails. Hence the compactness argument of Section~\ref{price} applies.

\paragraph{A one-step test for integer ratios.}
Suppose $d=mh$ and put $n=m+1$. In the band \eqref{band} write $i=k+1-Z_t$ for the distance to the upper stopping level and $U=A^i X$ for normalized wealth. The normalized children $H=A^{i-1}y$, $T=A^{i+m}z$ satisfy
\begin{equation}\label{children}
 U=pH+qT,\qquad H=H_j(U)=A^{i/j-1}U^{1-1/j}.
\end{equation}
Thus equality in \eqref{chord} requires $1\le U\le A$ through the hit. At a live state with $i=1$ a win must hit, so $H=1$ and $U\le W:=p+qA$.

\emph{If some $1<u<A$ satisfies}
\begin{equation}\label{gaptest}
 p u^{1-1/n}+qA < u < p u(A/u)^{1/m}+q ,
\end{equation}
\emph{then the restricted infimum exceeds $V$ at arbitrarily small starts.}
These inequalities say exactly that no allowed index keeps both children in the band at $i=n$, $U=u$. Indeed $1\le H_n\le u\le H_m\le A$. Since $H_j$ decreases in $j$, the left inequality excludes $j\ge n$ by $T>A$ and the right excludes $j\le m$ by $T<1$. If either fails, $j=n$ or $j=m$, respectively, works for this step.

To see why this local gap persists, take $2\le i\le n$, $1\le U\le u$. Only $j=i$ can possibly keep both children in the band. For $j<i$,
\[
 H_j/U\ge (A/U)^{1/(i-1)}\ge(A/u)^{1/m},
\]
so the right inequality in \eqref{gaptest} gives $pH_j+q>U$. For $j>i$, if $H_j\ge1$ then
\[
 U/H_j\ge U/H_{i+1}=(AH_{i+1})^{1/i}\ge A^{1/n}>W,
\]
whereas $U/H_j=p+qT/H_j\le W$ for $T\le A$. Here $q=(A-1)/(A^n-1)$, so
\[
 W-1=\frac{A-1}{\sum_{b=0}^{n-1}A^b}
 <\frac{A-1}{\sum_{b=0}^{n-1}A^{b/n}}=A^{1/n}-1 .
\]

Set $w_0=u^{1/n}$ and $w_{s+1}=p+qw_s^n$. Strict convexity and the fixed points $1,A$ give $w_s\downarrow1$. From $i=1$, $U=w_{s+1}$, a loss forces $i=n$, $U=w_s^n$. This is impossible for $s=0$. Otherwise $m$ successive wins force a return to $i=1$, $U=w_s$, since $H_i(w_s^i)=w_s^{i-1}$. Induction excludes every $w_s$, $s\ge1$, at distance one.

Fix any large $k$ satisfying \eqref{fillcond}. For each $2\le i\le k+1$, $U=1$ forces $H=T=1$, hence $j=i$. This index remains forced near one by compactness after deleting the isolated index $i$. Take $s$ large enough that $w_s^i$ lies in each such neighborhood and $w_s^{k+1}<A$. From $x=(w_s/A)^{k+1}$, equality in Theorem~\ref{fill} would then force the impossible state $i=1$, $U=w_s$ after $k$ heads. This proves the test.

\begin{theorem}\label{drift}
Suppose $r=1/2$ or $d/h$ is nonintegral. There are arbitrarily small starting fortunes at which the infimum over all policies using these wagers strictly exceeds $V$. Randomization, dependence on the past and the option of a zero stake are allowed.
\end{theorem}
\begin{proof}
\emph{Noninteger ratio.} Under $\Q$ let $b=\Q(\sup_t S_t>0)$. Conditioning on the first toss gives $b\le r+(1-r)e^{-d}<1$. By independence after the first strict record, two or more record increases occur with probability $b^2$. Each is at most $h$. In fact $\Q(\sup_t S_t>h)<b^2$, since with positive probability there are exactly two increases, each at most $h/2$. Let $\alpha$ be the fractional part of $d/h$ and take $J=\lceil1/(2\alpha)\rceil$, so $1/2\le J\alpha<1$. A block of $J$ tails followed by $\lceil Jd/h\rceil$ heads makes its first strict record at height $(1-J\alpha)h$. Repeat the block and require no further record.

Since $F(t+\epsilon)\uparrow\Q(\sup_j S_j>t)$ as $\epsilon\downarrow0$, choose $\epsilon>0$ with $F(h+\epsilon)<F(\epsilon)^2$. At $x=F(h+\epsilon)$, Lemma~\ref{barrier} forces a winning fortune $F(\epsilon)\in(\sqrt x,1)$, whereas $y_1(x)=1$ and $y_j(x)\le\sqrt x$ for $j\ge2$. From $F(kh+\epsilon)$ the same lemma forces this state after $k-1$ heads, and the starts tend to zero.

\emph{Integer ratio at even money.} Here $m\ge2$, $A=2p$ and $2q=A^{-m}$. We use \eqref{gaptest} with
\[
 w=1+\frac{q(A-1)}{1+mq},\qquad u=w^n.
\]
With $t=w-1$, the left inequality follows from
\[
 w^m(w-p)\ge(1+mt)(q+t)=qA+mt^2>qA.
\]
For the right, weighted AM--GM gives $p u(A/u)^{1/m}+q\ge [u(A/u)^{1/m}]^p$. It therefore suffices to show $u^{1+mq/p}<A$, which also puts $u$ in the band.

Since $2=A+A^{-m}\le A+A^{-2}$, we have $A\ge\varphi>8/5$. Hence $q<1/5$ and $mq<m(5/8)^m/2\le25/64<2/5$ since $m(5/8)^m$ decreases for $m\ge2$. Thus $nq<3/5$ and
\[
 (1+mq/p)\log u
 < nq\left(1+\frac{mq^2}{p(1+mq)}\right)(A-1)
 < \frac35\cdot\frac{11}{10}(A-1)<\log A .
\]
Here $\log A\ge 2(A-1)/(A+1)$ by convexity of $1/t$, and $A<2$.
\end{proof}
\paragraph{A first-wager obstruction.}
At Runyan's bias $p=\varphi/2$ with $r=1/2$, take $x=5/26$. Then $\varphi^{-4}<x<\varphi^{-3}$ and Theorem~\ref{fill} gives equality at $k=3$. On the first loss \eqref{band} requires $z\in[\varphi^{-6},\varphi^{-5}]$. Yet $z_j=2x-x^{1-1/j}$ increases with $j$ and
\[
 z_3<0.052<\varphi^{-6}<\varphi^{-5}<0.093<z_4 .
\]
These inequalities follow by squaring, cubing or taking fourth powers, using $2.236<\sqrt5<2.2361$. 

\subsection{An exact cutoff for equal logarithmic gains and losses}

When $d=h$ we have $AB=1$, hence $r=q=1/(1+A)$ and $p=A/(1+A)$ since $p>r$.

\begin{theorem}[Equal log steps]\label{unit}
Let $a$ be the unique root above one of $a^4-a^3-1=0$. If $1<A\le a$, the prescribed wagers suffice to attain $V(x)$ for every $0<x\le A^{-1}$. If $A>a$, the restricted infimum strictly exceeds $V(x)$ at arbitrarily small starting fortunes. The critical win probability is $a/(1+a)\approx 0.57988092944$.
\end{theorem}
\begin{proof}
Use \eqref{children} with $m=1$, so $W=2p$. The decisive choice is at $i=2$. For $j=1$ we have $H=A$, and $T\ge1$ requires $U\ge R:=pA+q$. For $j\ge2$, $H\le\sqrt U$, so $T\le A$ requires $U-p\sqrt U\le qA=p$. These necessary ranges overlap exactly when $R-p\sqrt R\le p$, since $U-p\sqrt U$ increases for $U\ge1$. As $R>p$, the cutoff follows from
\[
 (R-p)^2-p^2R=\frac{(A-1)(A^4-A^3-1)}{(A+1)^3}.
\]
The quartic increases strictly from $-1$ to infinity for $A\ge1$.

If $A>a$, take $u$ just below $R$. Then $p\sqrt u+qA<u<R$, precisely \eqref{gaptest} for $m=1$. This proves the negative assertion.

For $A\le a$ start in any cell with $k\ge1$. At $i\ge2$ use $j=i$ when $U<R$ and $j=i-1$ otherwise. In the first case
\[
 \sqrt U\le H=U^{1-1/i}\le U,\qquad
 U\le T\le (U-p\sqrt U)/q\le A .
\]
In the second, $U\le H\le A$ and $1\le(U-pA)/q\le T\le U$. From $i=2$ a win either hits the target or enters $i=1$ with coordinate $\sqrt U\le\sqrt R<W$. Indeed $W^2-pW=pW>p\ge R-p\sqrt R$. At a live state with $i=1$ the target wager therefore keeps both children in the band.

The band forces a hit no later than first passage to $k+1$, of finite mean. By \eqref{children} the stopped coordinate $(U-1)/(A-1)$ is a bounded $\PP$-martingale. Since hits are exact, it finishes at one for $Z_\tau=k$ and zero for $Z_\tau=k+1$, the only possibilities. Thus $\PP(Z_\tau=k)=\theta$, and Wald's identity gives \eqref{chord} with equality.
\end{proof}

At $p=6/11$, $r=5/11$ the wagers suffice on $(0,5/6]$. Hayes's $p=2/3$ lies above the cutoff. The positive result allows adaptive choice of $j$ and leaves optimality of the drift maximizer open.

\paragraph{Acknowledgment.}
The author used OpenAI's ChatGPT for mathematical reasoning, drafting, computational checks and reference searches.


\begin{thebibliography}{9}
\small\raggedright
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\bibitem{breiman} L. Breiman, \href{https://digicoll.lib.berkeley.edu/nanna/record/112884/files/math_s4_v1_article-05.pdf?registerDownload=1\&version=1\&withMetadata=0\&withWatermark=0}{Optimal gambling systems for favorable games}, \emph{Proceedings of the Fourth Berkeley Symposium on Mathematical Statistics and Probability}, vol.~1, University of California Press, 1961, 65--78.
\bibitem{hayes} T. P. Hayes, \href{https://arxiv.org/abs/1112.0829v1}{How not to win a million dollars: A counterexample to a conjecture of L. Breiman}, arXiv:1112.0829v1, 2011.
\bibitem{hoeffding} W. Hoeffding, \href{https://doi.org/10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables}, \emph{JASA} \textbf{58} (1963), 13--30.
\bibitem{kelly} J. L. Kelly, Jr., \href{https://doi.org/10.1002/j.1538-7305.1956.tb03809.x}{A new interpretation of information rate}, \emph{Bell Syst. Tech. J.} \textbf{35} (1956), 917--926.
\bibitem{kakeya} J. Marchwicki and P. Miska, \href{https://doi.org/10.1007/s00025-021-01479-2}{On Kakeya conditions for achievement sets}, \emph{Results Math.} \textbf{76} (2021), 181.
\bibitem{robbins} H. Robbins, \href{https://doi.org/10.1214/aoms/1177696786}{Statistical methods related to the law of the iterated logarithm}, \emph{Ann. Math. Statist.} \textbf{41} (1970), 1397--1409.
\bibitem{runyan} G. S. Runyan, \emph{Superfair Red-and-Black}, Ph.D. dissertation, University of Minnesota, September 1998, Ch.~4, pp.~59--107. UMI 9907521.
\bibitem{sudderth} B. Sudderth, \href{https://users.stat.umn.edu/~sudde001/personal_page/Goals.pdf}{How to control a process to a goal}, University of Minnesota lecture slides, 19 and 36.
\bibitem{ww} A. Wald and J. Wolfowitz, \href{https://doi.org/10.1214/aoms/1177730197}{Optimum character of the sequential probability ratio test}, \emph{Ann. Math. Statist.} \textbf{19} (1948), 326--339.
\end{thebibliography}
\end{document}